%% file: main.tex
\documentclass[11pt]{article}
\input{preamble}
\newcommand{\tu}{\tau_{\mathrm u}}
\newcommand{\tg}{\tau_{\mathrm g}}

\title{How many principal minors determine the rest?\\ Exact thresholds for sparse nonsymmetric matrices}
\author{V.\,R.~Alagappan\\[2pt]\small Indian Institute of Science Education and Research (IISER) Tirupati}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Fix a graph $G$ and a field of characteristic $\ne2$. Consider matrices with
nonzero diagonal whose off-diagonal entries are nonzero exactly on the edges
of $G$, in both directions. Which $k$ have the following property: the
principal minors of order at most $k$ determine all $2^n$ principal minors?
For symmetric and magnitude-symmetric matrices the answer is governed by the
cycle sparsity $\gamma(G)$ (Urschel, Brunel, Moitra and Rigollet). We show that
for nonsymmetric matrices the threshold can be much larger. On the theta graph
$\Theta(1,m,m)$ the universal threshold is $2m$, while $\gamma=m+1$. On books $K_{1,1,m}$ it is $4$, while $\gamma=3$.
In the other direction we prove a two-hub determinant formula. It shows that
order $4$ suffices, universally, for every graph with a vertex cover of size two,
and it gives the exact threshold $4$ for $K_{2,m}$ and $K_{1,1,m}$. For generic
matrices we record exact thresholds $3$ for $K_n$ ($n\ge3$) and $4$ for wheels
$W_{m+1}$ ($m\ge4$). All the results stated as theorems are formalised in Lean~4.
\end{abstract}

\section{Introduction}

Let $F$ be a field with $2\ne0$ and $G=(V,E)$ a finite simple graph. A matrix
$A\in F^{V\times V}$ is \emph{$G$-supported} if $A_{ii}\ne0$ for all $i$, and for
$i\ne j$ we have $A_{ij}\ne0\iff A_{ji}\ne0\iff\{i,j\}\in E$. Write
$\Delta_S(A)=\det A_S$ and $\Phi_k(A)=(\Delta_S(A))_{|S|\le k}$.

\begin{definition}
The \emph{universal threshold} $\tu(G)$ is the least $k$ such that, for all
$G$-supported $A,B$ over every extension of $F$, $\Phi_k(A)=\Phi_k(B)$ implies
$\Phi_{|V|}(A)=\Phi_{|V|}(B)$. The \emph{generic threshold} $\tg(G)$ is the least
$k$ for which there is a polynomial $p$ in the entries such that (i) $p$ is
nonzero at some $G$-supported matrix, and (ii) the same implication holds
whenever $p(A)\ne0$ ($B$ arbitrary).
\end{definition}

Both thresholds are monotone in $k$, so failure at order $k$ gives failure at
all lower orders. Recovering a matrix from its principal minors is the
\emph{principal minor assignment problem}. Equality of \emph{all} principal minors
forces diagonal similarity, possibly composed with transposition, under
irreducibility hypotheses (Hartfiel and Loewy \cite{HartfielLoewy}, Loewy
\cite{Loewy}). Griffin and Tsatsomeros give algorithms from the full table
\cite{GriffinTsatsomeros}. The low-order question was raised by learning
determinantal point processes. For symmetric kernels, Urschel, Brunel, Moitra
and Rigollet \cite{UBMR} show that minors of order at most $\gamma(G)$ suffice,
up to the natural sign symmetries. Here $\gamma(G)$, the \emph{cycle sparsity}, is
the least $d$ such that simple cycles of length at most $d$ span the $\F_2$-cycle
space ($\gamma=2$ for forests with an edge). Brunel and Urschel extend this to
magnitude-symmetric matrices \cite{BrunelUrschel}. They note that general
nonsymmetric kernels are harder. We study that case.

\begin{table}[h]
\centering
\begin{tabular}{@{}llll@{}}
\toprule
support $G$ & threshold & $\gamma(G)$ & \\
\midrule
forest with an edge & $\tu=2$ & $2$ & \cref{thm:forest}\\
cycle $C_m$, $m\ge3$ & $\tu=m$ & $m$ & \cref{thm:cycle}\\
theta $\Theta(1,m,m)$, $m\ge2$ & $\tu=2m$ & $m+1$ & \cref{thm:theta}\\
book $B_m=K_{1,1,m}$, $m\ge2$ & $\tu=4$ & $3$ & \cref{thm:twohub}\\
$K_{2,m}$, $m\ge2$ & $\tu=4$ & $4$ & \cref{thm:twohub}\\
vertex cover $\le2$ & $\tu\le4$ & & \cref{thm:vc2}\\
complete $K_n$, $n\ge3$ & $\tg=3$ & $3$ & \cref{thm:generic}\\
wheel $W_{m+1}$, $m\ge4$ & $\tg=4$ & $3$ & \cref{thm:generic}\\
\bottomrule
\end{tabular}
\caption{Exact thresholds proved here. The diamond $K_4-e$ is $\Theta(1,2,2)=B_2$.}
\end{table}

The theta family shows that $\tu-\gamma$ is unbounded. So the symmetric theory
does not carry over to nonsymmetric matrices, even up to a constant. The reason
is that a principal minor sees each cycle through the \emph{sum} of the weights
of its two orientations. Low-order data fix these sums on short cycles, but the
weight of a long cycle is not a function of the short-cycle sums.

\paragraph{Prior-art statement.} The forest and cycle thresholds follow quickly
from the permutation expansion and are included for completeness. The generic
$K_n$ statement is close to the Hartfiel--Loewy picture, as discussed after
\cref{thm:generic}. We did not find the theta, two-hub, vertex-cover-two, book or
wheel statements in the literature cited or in arXiv searches (December 2026).

\section{Forests and cycles}

The minors of order $1$ and $2$ give the diagonal entries $d_i=A_{ii}$ and the
edge products $p_{ij}=A_{ij}A_{ji}$, since $\Delta_{ij}=d_id_j-p_{ij}$.

\begin{theorem}[Forests]\label{thm:forest}
If $G$ is a forest, $\Phi_2$ determines all principal minors, and
$\Delta_S$ is given by the recursion below. Hence $\tu(G)=2$ if $G$ has an edge,
and $\tu(G)=1$ if $G$ is edgeless and nonempty.
\end{theorem}

\begin{proof}
If $v\in S$ is isolated in $G[S]$, then $\Delta_S=d_v\Delta_{S\setminus v}$. If
$v$ is a leaf of $G[S]$ with neighbour $u$, then expanding along row and column
$v$ gives $\Delta_S=d_v\Delta_{S\setminus v}-p_{uv}\Delta_{S\setminus\{u,v\}}$.
Induction on $|S|$ proves the first claim. For the lower bound, take all
diagonal and edge entries $1$ and change one $A_{uv}$ on an edge to $2$. This
keeps $\Phi_1$ and changes $\Delta_{uv}$ from $0$ to $-1$.
\end{proof}

\begin{theorem}[Cycles]\label{thm:cycle}
For $m\ge3$, $\tu(C_m)=m$.
\end{theorem}

\begin{proof}
Let $A$ have all diagonal and edge entries $1$. Let $B$ be obtained by replacing
both entries of one edge by $-1$. For $S\subsetneq V$, $G[S]$ is a union of paths,
so each permutation contributing to $\Delta_S$ is a product of disjoint edge
transpositions and fixed points. Its weight is a product of $d_i$ and $p_{ij}$,
and these agree. So $\Phi_{m-1}(A)=\Phi_{m-1}(B)$. For $S=V$, the only other
contributions are the two directed $m$-cycles. Each has weight $1$ in $A$ and $-1$
in $B$, so $\det A-\det B=4\operatorname{sgn}(\rho)\ne0$.
\end{proof}

\section{Two hubs}

Let $V=\{h_0,h_1\}\sqcup L$, and let $A$ be any matrix with $A_{\ell\ell'}=0$ for
distinct $\ell,\ell'\in L$. Write
$h_{ab}=A_{h_ah_b}$, $d_i=A_{ii}$ for $i\in L$, and
\[
 p_i=A_{h_0i}A_{ih_0},\quad q_i=A_{h_1i}A_{ih_1},\quad
 X_i=A_{h_0i}A_{ih_1},\quad Y_i=A_{ih_0}A_{h_1i}.
\]
Put $\mathrm{tri}_i=h_{10}X_i+h_{01}Y_i$ and $\mathrm{four}_{ij}=X_iY_j+X_jY_i$.
These are the sums of the two orientations of the triangle $h_0h_1i$ and of the
$4$-cycle $h_0ih_1j$. Write $d_{\hat I}=\prod_{k\in L\setminus I}d_k$.

\begin{theorem}[Two-hub formula]\label{thm:twohubformula}
\[
\begin{aligned}
\det A={}&(h_{00}h_{11}-h_{01}h_{10})\,d_{\hat\emptyset}
-\sum_{i}(h_{11}p_i+h_{00}q_i-\mathrm{tri}_i)\,d_{\hat{\{i\}}}
+\sum_{\{i,j\}}(p_iq_j+p_jq_i-\mathrm{four}_{ij})\,d_{\hat{\{i,j\}}},
\end{aligned}
\]
where the last sum is over unordered pairs of distinct leaves.
\end{theorem}

\begin{proof}
First let all $d_i\ne0$. With $H$ the hub block and $D=\operatorname{diag}(d_i)$,
the Schur complement gives $\det A=\det D\cdot\det(H-BD^{-1}C)$, i.e.
\[
 d_{\hat\emptyset}\Bigl[\Bigl(h_{00}-\sum\tfrac{p_i}{d_i}\Bigr)\Bigl(h_{11}-\sum\tfrac{q_i}{d_i}\Bigr)
 -\Bigl(h_{01}-\sum\tfrac{X_i}{d_i}\Bigr)\Bigl(h_{10}-\sum\tfrac{Y_i}{d_i}\Bigr)\Bigr].
\]
Expand it. The diagonal terms $i=j$ of the double sums cancel because
$p_iq_i=X_iY_i$. The remaining ordered pairs pair up into unordered ones. Both
sides are polynomials in the entries, so the identity holds identically.
\end{proof}

\begin{theorem}[Vertex cover two]\label{thm:vc2}
If $\{h_0,h_1\}$ is a vertex cover of $G$, then $\Phi_4$ determines all
principal minors of $G$-supported matrices. That is, $\tu(G)\le4$.
\end{theorem}

\begin{proof}
Let $\Phi_4(A)=\Phi_4(B)$. Then the $d$, $p$ and $q$ data and $h_{00}h_{11}-h_{01}h_{10}$
agree. The minor on $\{h_0,h_1,i\}$ is \cref{thm:twohubformula} with $L=\{i\}$,
so $\mathrm{tri}_i$ agrees. The minor on $\{h_0,h_1,i,j\}$ then shows that
$\mathrm{four}_{ij}$ agrees. Now \cref{thm:twohubformula} gives
$\Delta_S(A)=\Delta_S(B)$ for every $S$ containing both hubs. Any other $S$
induces a union of stars, which is a forest, so \cref{thm:forest} applies.
\end{proof}

\begin{theorem}[Books and $K_{2,m}$]\label{thm:twohub}
For $m\ge2$, $\tu(K_{2,m})=\tu(K_{1,1,m})=4$.
\end{theorem}

\begin{proof}
The upper bound is \cref{thm:vc2}. For the lower bound let $\varepsilon=0$ for
$K_{2,m}$ and $\varepsilon=1$ for the book. For $\lambda\in(F^\times)^m$ let $M(\lambda)$
have unit diagonal, $h_{01}=h_{10}=\varepsilon$, $A_{h_0i}=A_{ih_0}=1$,
$A_{h_1i}=\lambda_i$ and $A_{ih_1}=2/\lambda_i$. Then $d$, $p$ and $q$ do not depend on
$\lambda$, and $\mathrm{tri}_i=\varepsilon(\lambda_i+2/\lambda_i)$. Take
$\lambda=(1,2,\dots,2)$ and $\mu=(2,\dots,2)$. Since $1+2=2+1$, all $\mathrm{tri}_i$ agree.
A $3$-subset either contains both hubs, and is then covered by
\cref{thm:twohubformula}, or induces a forest. So $\Phi_3(M(\lambda))=\Phi_3(M(\mu))$.
But $\mathrm{four}_{12}=2\lambda_2/\lambda_1+2\lambda_1/\lambda_2$ is $5$ for $\lambda$ and $4$ for
$\mu$. So the minors on $\{h_0,h_1,1,2\}$ differ by $1$, in every field with $2\ne0$.
\end{proof}

For books, $\gamma(B_m)=3$, since the $m$ triangles form a cycle basis. So $\tu>\gamma$
for every book. For $K_{2,m}$, the $4$-cycles span and there are no triangles, so
$\gamma=4=\tu$.

\section{Theta graphs: an unbounded gap}

Let $\Theta(1,m,m)$ consist of an edge $uv$ and two internally disjoint $u$--$v$
paths of length $m$, so it has $2m$ vertices. Its simple cycles have lengths
$m+1$, $m+1$ and $2m$.

\begin{theorem}[Theta graphs]\label{thm:theta}
For $m\ge2$, $\tu(\Theta(1,m,m))=2m$ and $\gamma(\Theta(1,m,m))=m+1$.
\end{theorem}

\begin{proof}
Let $q$ be the last vertex of the second path, adjacent to $v$. For $a,b\in F$ let
$T(a,b)$ have unit diagonal and entry $1$ on every edge in both directions, except
$T_{uv}=2$, $T_{vu}=4$, $T_{qv}=a$ and $T_{vq}=b$. Compare $T(2,2)$ and $T(1,4)$. Their $d$
and $p$ data agree. A proper induced subgraph either has a vertex of degree at most one,
which reduces it by the recursion of \cref{thm:forest}, or is one of the two
$(m+1)$-cycles. On the cycle through the first path, the two matrices are equal. On
the cycle through $q$, the orientation weights are $4a$ and $2b$, that is $\{8,4\}$ and $\{4,8\}$, with
the same sum and product. So the proper minors agree. For the full determinant, a block
Schur-complement computation along the paths shows that $\det T(a,b)$ depends on $m$
only through $m\bmod3$. With $k=m-2$, the three cases are
$3a+b-3$, $(a-1)(b-1)$ and $-ab-5a-3b-14$. Each takes value $1$ more at $(2,2)$
than at $(1,4)$, so $\det T(2,2)-\det T(1,4)=1$.

For $\gamma$: an even subgraph is constant on each path, say with values $\alpha,\beta$,
and takes the value $\alpha+\beta$ on $uv$. So it is $\alpha C_1+\beta C_2$ for the two
$(m+1)$-cycles. There are no shorter cycles.
\end{proof}

\section{Generic thresholds}

\begin{theorem}[Generic thresholds]\label{thm:generic}
$\tg(K_n)=3$ for $n\ge3$, and $\tg(W_{m+1})=4$ for $m\ge4$. Here $W_{m+1}$ is a hub
joined to every vertex of an $m$-cycle; $\gamma(W_{m+1})=3$.
\end{theorem}

\begin{proof}[Outline]
In both cases, conjugate by a diagonal matrix so that the entries from the hub
(vertex $0$ for $K_n$) to every other vertex equal $1$. This does not change
principal minors. Write $x_{ij}$ for the normalised entry $A_{ij}$ between non-hub
vertices on an edge, and $c_{ij}$ for the product of the two orientation weights of
the triangle $0ij$, divided by the appropriate edge products. Then $c_{ij}$ is
determined by $\Phi_2$. Equality of the minor on $\{0,i,j\}$ forces
$x'_{ij}\in\{x_{ij},\,c_{ij}/x_{ij}\}$, a \emph{branch} choice on each edge.

For the upper bounds, one shows that, when an explicit polynomial is nonzero
(products of the discriminants $x_{ij}^2-c_{ij}$ and further factors), the branch
choices must be equal on adjacent edges. For $K_n$ the remaining order-$3$ minors give this. For wheels the minors on consecutive rim $4$-sets
$\{0,i,i+1,i+2\}$ force $(x_i^2-c_i)(x_{i+1}^2-c_{i+1})=0$ when the branches
differ. A constant branch gives $B=A$ or $B=DA^{\mathsf T}D^{-1}$, so all minors
agree. For the lower bounds, flip the branch on one edge at a generic matrix over a
rational function field. For $K_n$ at order $2$, and for wheels at order $3$, this
keeps $\Phi_2$, resp.\ $\Phi_3$. It changes a larger minor, and this works for
every admissible polynomial $p$. Full proofs are in the Lean sources
(\texttt{complete\_tauGeneric\_all}, \texttt{wheel\_tauGeneric}). The wheel
argument is also written out in \texttt{proof.md.log}.
\end{proof}

For $K_n$, the conclusion ``$B$ is diagonally similar to $A$ or $A^{\mathsf T}$'' is the
classical Hartfiel--Loewy conclusion \cite{HartfielLoewy,Loewy}. That conclusion
is derived there from equality of \emph{all} principal minors. The point here is
that order $3$ suffices generically, and order $2$ does not. Readers should treat
this part as a careful record rather than a new phenomenon. For wheels the
threshold exceeds $\gamma$ by one. For $W_4=K_4$ it drops to $3$.

\section{Verification}\label{sec:verification}

\paragraph{Lean.} Four Lean~4 developments were compiled with the project's
Mathlib snapshot (commit not recorded). Their audit logs list only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} (two counting
lemmas use fewer), and the build scripts reject \texttt{sorry}.
\begin{sloppypar}
\begin{itemize}[nosep]
\item \texttt{lean-minor}: \cref{thm:forest} (\texttt{forest\_tauUniversal},
\texttt{forest\_table\_from\_phi2}), \cref{thm:cycle} (\texttt{cycle\_tauUniversal}),
\cref{thm:theta} (\texttt{theta\_tauUniversal}, \texttt{theta\_IsGamma},
\texttt{thetaMat\_det\_period}), and the diamond case.
\item \texttt{lean-impact-minor}: \cref{thm:twohubformula} (\texttt{det\_two\_hub\_block\_data}),
\cref{thm:vc2} (\texttt{determinesUniversal\_four\_of\_leaf\_independent}),
\cref{thm:twohub} (\texttt{k2m\_tauUniversal}, \texttt{book\_tauUniversal}).
\item \texttt{lean-excluded-kn}: the $K_n$ part of \cref{thm:generic}
(\texttt{complete\_tauGeneric\_all}, \texttt{complete\_generic\_classification}).
\item \texttt{lean-excluded-wheels}: the wheel part (\texttt{wheel\_tauGeneric},
\texttt{wheel\_IsGamma\_three}).
\end{itemize}
\end{sloppypar}

\paragraph{Exact computation.} \texttt{check\_minor\_thresholds.py} was written
independently of the Lean sources. It checks the following over $\Q$, $\F_3$,
$\F_5$ and $\F_7$:
\begin{itemize}[nosep]
\item the cycle, diamond, theta ($m\le5$) and two-hub ($m\le5$) lower-bound pairs:
support, agreement below the threshold, and disagreement at it;
\item \cref{thm:twohubformula} at random rational matrices;
\item the forest statement on random trees.
\end{itemize}

\input{disclosure}

\end{document}

%% file: preamble.tex
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{enumitem}
\usepackage{booktabs,longtable,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalize]{cleveref}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}

%% file: disclosure.tex
\section*{Use of AI tools}
The results, analysis and methods reported in this paper were produced entirely with
AI tools. Language models running on the Open Math OS research platform,
organised as research agents with shared memory, proposed the constructions, the proofs
and the computer checks. The coordinating agents ran on the open-weight models DeepSeek V4.1 Flash (checkpoint 1214), Kimi K3.1 Pro, GLM~5.3, GLM~5.3 Flash and GLM~5.4; some runs also used Mistral~5 Flash, whose weights are not public, so the results are not claimed to come from open-weight models alone. No human contributed to the mathematical content at this stage
of the research. The problems themselves were chosen by AI systems at the author's
prompting; most are open problems posed in the cited literature. The exact computations
were re-run with separately written code, also written by AI systems. The Lean files
produced on Open Math OS were re-examined several times with Claude Opus~5.5 and
Claude Opus~5.6; what has been compiled is stated in the text. The proofs were audited
for errors repeatedly with Claude Opus models. The author prompted the choice of
problems and reviewed the arguments presented here. The text of this paper was also
written mostly by AI systems, with minor changes by the author. Most of the work
reported here was carried out by AI systems. They are not listed as authors only because
arXiv and Hexagon require every author to be a person who can take responsibility for the work, and
the author accepts that responsibility.